\pdfoutput=1
\documentclass[11pt]{extarticle}

\usepackage[left=1in,right=1in,top=1in,bottom=1.3in]{geometry}
\usepackage{amsmath, amssymb, amsthm, indentfirst, xcolor, mathtools, listings}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}

\usepackage[breaklinks,backref=page]{hyperref}
\usepackage{cleveref}
\hypersetup{
    colorlinks = true,
    urlcolor = orange,
    linkcolor = orange,
    citecolor = orange,
    filecolor = orange,
    pdftitle = {Odd-distance graphs in the Manhattan metric},
    pdfauthor = {Arsenii Sagdeev}
}

\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{%
    \ifcase #1\textcolor{orange}{Not cited.}%
    \or $\uparrow$#2%
    \else $\uparrow$#2%
    \fi%
}
\let\OLDthebibliography\thebibliography
\renewcommand\thebibliography[1]{%
    \OLDthebibliography{#1}
    \setlength{\parskip}{0pt}
    \setlength{\itemsep}{0pt plus 0.3ex}
}

\newtheorem{Theorem}{Theorem}
\newtheorem{Proposition}{Proposition}
\newtheorem{Lemma}{Lemma}
\newtheorem{Example}{Example}
\newtheorem{Remark}{Remark}

\crefname{Theorem}{theorem}{theorems}
\Crefname{Theorem}{Theorem}{Theorems}
\crefname{Proposition}{proposition}{propositions}
\Crefname{Proposition}{Proposition}{Propositions}
\crefname{Lemma}{lemma}{lemmas}
\Crefname{Lemma}{Lemma}{Lemmas}
\crefname{Example}{example}{examples}
\Crefname{Example}{Example}{Examples}
\crefname{Remark}{remark}{remarks}
\Crefname{Remark}{Remark}{Remarks}

\newcommand{\sm}{\setminus}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\x}{\mathbf x}
\newcommand{\y}{\mathbf y}
\newcommand{\z}{\mathbf z}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Godd}[1]{\mathcal{G}_{\operatorname{odd}}\!\left(#1\right)}

\definecolor{codegreen}{rgb}{0,0.6,0}
\definecolor{codegray}{rgb}{0.5,0.5,0.5}
\definecolor{codepurple}{rgb}{0.58,0,0.82}
\definecolor{backcolour}{rgb}{0.95,0.95,0.92}
\lstdefinestyle{mystyle}{
    language=C++,
    backgroundcolor=\color{backcolour},
    commentstyle=\color{codegreen},
    keywordstyle=\color{magenta},
    numberstyle=\tiny\color{codegray},
    stringstyle=\color{codepurple},
    basicstyle=\ttfamily\footnotesize,
    breakatwhitespace=false,
    breaklines=true,
    captionpos=b,
    keepspaces=true,
    numbers=left,
    numbersep=5pt,
    showspaces=false,
    showstringspaces=false,
    showtabs=false,
    tabsize=2
}
\title{Odd-distance graphs in the Manhattan metric}
\author{Arsenii Sagdeev\thanks{Karlsruhe Institute of Technology, Karlsruhe, Germany, \href{mailto:sagdeevarsenii@gmail.com}{\tt sagdeevarsenii@gmail.com}.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
    For a metric space $X$, let $\mathcal{G}_{\operatorname{odd}}({X})$ be the graph joining pairs of points at odd integral distance. We prove that $2^{1-n}n^{n/2} \le \omega(\mathcal{G}_{\operatorname{odd}}({\mathbb{R}_1^n}))  \le n!(0.743+o(1))^n$, asymptotically improving upon the lower bound $\omega(\mathcal{G}_{\operatorname{odd}}({\mathbb{R}_1^n})) \ge 2^n$ of Espuny D\'{i}az, Hogan, Illingworth, Michel, Portier, and Yan. We further prove that $\chi(\mathcal{G}_{\operatorname{odd}}({\mathbb{R}_1^n})) \ge 2n!$. Together with the upper bound of Golovanov, Kupavskii, and Sagdeev, the latter result determines this chromatic number up to a polynomial factor. For every fixed $m\ge1$, we also show that the largest odd-distance set in the dyadic grid $(2^{-m}\mathbb{Z})^n$ has size $2^{mn-o(n)}$. The clique construction uses parity functions on subsets, while the chromatic lower bound follows from estimates for additive cubes in cyclic groups. Finally, we determine the clique numbers in dimensions three and four to be $8$ and $32$, respectively, and prove that the chromatic number in dimension three is between $14$ and $16$. The lower bound $14$ is computer-assisted; its complete verification code is included.
\end{abstract}

\noindent
{\small \textbf{AI disclosure.} Starting with GPT-5.4, the author tested all the new models on this problem. The first one who achieved significant progress was GPT-5.5, who discovered Example 1 on the 12th of June, which led to the lower bound $\omega(\mathcal{G}_{\operatorname{odd}} ({\mathbb{R}_1^n}))\ge 2^{4n/3-O(1)}$, yet was unable to get a super-exponential lower bound. The next step was made by GPT-5.6 Sol, who essentially obtained all the results in this paper on the 15th of July, while the subsequent models, including the latest GPT-6.3 Astra, managed to improve only the lower-order terms. The author's contribution to the project is limited to persistent prompting, writing this disclosure note, and developing a short argument in Section~2.1. The author currently has no intention to prepare this text for journal submission, at least not before the growth rates are determined asymptotically. The author will test future models on this problem and will update this submission if a better bound is found.}

\section{Introduction}

For a metric space $X$, let $\Godd{X}$ be the graph on its points in which two vertices are adjacent if their distance is an odd integer. A clique in this graph is called an \textit{odd-distance set}. Thus $\omega(\Godd{X})$ is the largest size of such a set, while $\chi(\Godd{X})$ is the minimum number of colors needed to color $X$ without a monochromatic odd-distance pair. Let $\R_p^n$ denote $\R^n$ equipped with the $\ell_p$-distance. In particular, $\|\x\|_1=\sum_{i=1}^n|x_i|$ is the Manhattan norm and $\|\x\|_\infty=\max_i|x_i|$ is the maximum norm.

The Euclidean odd-distance clique problem is classical. Graham, Rothschild, and Straus~\cite{GRS} proved that
\[
    \omega(\Godd{\R_2^n})=
    \begin{cases}
        n+2,&n\equiv14\pmod{16},\\
        n+1,&\text{otherwise}.
    \end{cases}
\]
In contrast, the corresponding chromatic problem was resolved only recently. Rosenfeld asked whether the odd-distance graph of the Euclidean plane has finite chromatic number. Despite successive finite lower bounds, see, e.g., Ardal, Ma\v{n}uch, Rosenfeld, Shelah, and Stacho~\cite{AMRSS}, this question remained open until Davies~\cite{Davies} proved that every finite coloring of the plane contains a monochromatic odd-distance pair. Consequently, $\chi(\Godd{\R_2^n})=\aleph_0$ for every $n\ge2$; the upper bound follows by partitioning space into countably many sets of diameter less than one. Davies's theorem does not require the color classes to be measurable.

In the maximum metric, both quantities are equal to $2^n$. Indeed, the vertices of the unit cube give an odd-distance set of this size. From the other direction, color $\x$ by the parities of $\lfloor x_1\rfloor,\ldots,\lfloor x_n\rfloor$. If two points are at an odd maximum distance, then some two corresponding coordinates differ by an odd integer, and their floors have different parities. We refer to Golovanov, Kupavskii, and Sagdeev~\cite{GKS} for the odd-distance problem, and to Frankl, Kupavskii, and Sagdeev~\cite{FKS} for the broader max-norm Ramsey setting. In the present paper, we complement these results by studying the Manhattan metric.

Every equilateral set in a normed space can be scaled to become an odd-distance set. In $\R_1^n$, the vertices of the cross-polytope give an equilateral set of size $2n$, while Alon and Pudl\'{a}k~\cite{AP} proved that every such set has size $O(n\log n)$. The odd-distance problem behaves quite differently. (We emphasize that very recently, Chalmers and Ziegler~\cite{ChZi}, using ChatGPT Astra, found a larger equilateral set in $\R_1^n$ of size $\Omega(n\sqrt{\log\log n})$ for infinitely many dimensions, disproving Kusner's longstanding conjecture that the cross-polytope is always the largest such set.) Golovanov, Kupavskii, and Sagdeev~\cite{GKS} proved that $\omega(\Godd{\R_1^n})\ge \frac{7}{3}n-O(1)$ and, using a covering argument of Erd\H{o}s and Rogers~\cite{ER}, proved that
\begin{equation}\label{eq:known-upper}
    \chi(\Godd{\R_1^n})\le(4+o(1))n!\,n\log n.
\end{equation}
Espuny D\'{i}az, Hogan, Illingworth, Michel, Portier, and Yan~\cite{EDHIMPY} constructed $2^n$ points with pairwise odd Manhattan distances. They further proved that their construction is optimal among sets with half-integer coordinates. Our first theorem shows that the unrestricted clique number grows superexponentially.

\begin{Theorem}\label{thm:cliques}
    For every $n\ge1$, we have
    \[
        2^{1-n}n^{n/2}\le\omega(\Godd{\R_1^n})\le2n!\,\delta_T(B_1^n) \le n!(0.743+o(1))^n,
    \]
    where $B_1^n=\{\x\in\R^n:\|\x\|_1<1\}$ is the unit ball and $\delta_T(B_1^n)$ is its translative packing density. In addition, if $n$ is a power of two, then $\omega(\Godd{\R_1^n})\ge2n^{n/2}$.
\end{Theorem}

Here the translative packing density is the supremum of the proportion of space covered by pairwise disjoint translates of the body. The numerical upper bound follows from Rankin~\cite{Rankin}; see also Sah, Sawhney, Stoner, and Zhao~\cite{SSSZ}. We use the same periodic independent set as in~\cite{GKS}, but pack its translates around the points of a clique rather than cover space with them.

For the lower bound, following~\cite{EDHIMPY}, we first consider dyadic coordinates. For $m\ge0$, let $f_m(n)=\omega(\Godd{(2^{-m}\Z)^n})$, where the grid carries the Manhattan metric. Equivalently, $f_m(n)$ is the largest size of a set $A\subset\Z^n$ such that $\|\x-\y\|_1\equiv2^m\pmod{2^{m+1}}$ for all distinct $\x,\y\in A$. We call such a set an \textit{$m$-odd-distance set}. The dyadic reduction in~\cite{EDHIMPY} gives $\omega(\Godd{\R_1^n})=\max_{m\ge0}f_m(n)$. A parity argument shows that $f_0(n)=2$, while the half-integer result in~\cite{EDHIMPY} states that $f_1(n)=2^n$. We determine the exponential rate for every fixed $m$.

\begin{Theorem}\label{thm:dyadic}
    For every fixed $m\ge1$, we have $f_m(n)=2^{mn-o(n)}$ as $n\to\infty$.
\end{Theorem}

The construction generalizes the coordinate splitting in~\cite{EDHIMPY}. Namely, we replace one coordinate by a constant-sum odd-distance set, which we call a block. Each block consists of the subset sums of integer vectors chosen so that the last nonzero summand in a difference determines its coordinatewise signs. Parity functions on subsets of $[s]$ give the required distance congruences. This proves both \Cref{thm:dyadic} and the lower bounds in \Cref{thm:cliques}.

Next, we determine the chromatic number up to a polynomial factor.

\begin{Theorem}\label{thm:chromatic}
    For every $n\ge1$, we have $\chi(\Godd{\R_1^n})\ge2n!$. Consequently,
    \[
        2n!\le\chi(\Godd{\R_1^n})\le(4+o(1))n!\,n\log n
    \]
    and $\log\chi(\Godd{\R_1^n})=n\log n-n+O(\log n)$.
\end{Theorem}

In particular, \Cref{thm:cliques,thm:chromatic} show that the chromatic number exceeds the clique number at least by an exponential factor. To prove \Cref{thm:chromatic}, we first transfer a coloring of $\R^n$ to a finite graph defined by signed congruences. We then bound its independent sets by counting additive cubes in subsets of a cyclic group that avoid antipodal pairs. The main tools are Kneser's addition theorem and repeated Cauchy--Schwarz; neither measurability nor periodicity of the original coloring is assumed. The resulting independence density is sharp.

\Cref{sec:cliques} contains the proofs of \Cref{thm:cliques,thm:dyadic}, and \Cref{sec:chromatic} proves \Cref{thm:chromatic}. For the sake of completeness, we also consider small dimensions. \Cref{app:small-cliques} determines the clique numbers in dimensions three and four to be $8$ and $32$, respectively. \Cref{app:chromatic3} gives $14\le\chi(\Godd{\R_1^3})\le16$, with the complete verification code for its computer-assisted lower bound in \Cref{app:code}.

In what follows, $[s]=\{1,\ldots,s\}$. All logarithms are natural unless a base is specified, and all asymptotic statements concern $n\to\infty$ unless another limit is indicated.

\section{The clique number}\label{sec:cliques}

\subsection{The packing upper bound} \label{sec:2.1}

\begin{proof}[Proof of the upper bound in \Cref{thm:cliques}]
    Following~\cite{GKS}, let
    \[
        \Lambda=\left\{\z\in\Z^n:\sum_{i=1}^n z_i\equiv0\pmod2\right\},
        \qquad S=\Lambda+\tfrac12 B_1^n.
    \]
    Observe that $S$ contains no odd-distance pair. Indeed, if $\x=\lambda+\mathbf u$ and $\y=\mu+\mathbf v$, where $\lambda,\mu\in\Lambda$ and $\mathbf u,\mathbf v\in\tfrac12 B_1^n$, then
    \[
        \bigl|\|\x-\y\|_1-\|\lambda-\mu\|_1\bigr|\le\|\mathbf u-\mathbf v\|_1<1,
    \]
    while $\|\lambda-\mu\|_1$ is an even integer.

    Now let $A$ be a finite clique in $\Godd{\R_1^n}$. The sets $\x+S$, $\x\in A$, are pairwise disjoint, as otherwise $S$ would contain two points whose difference is the difference of two distinct points of $A$. Moreover, distinct points of $\Lambda$ have Manhattan distance at least $2$. Thus the translates of $\tfrac12 B_1^n$ centered at the points of $A+\Lambda$ form a packing. Since $\det\Lambda=2$ and $\vol(\tfrac12 B_1^n)=1/n!$, this packing has density $|A|/(2n!)$. Packing density is unchanged by scaling, so $|A|\le2n!\,\delta_T(B_1^n)$, as desired. Finally, Rankin's estimate~\cite{Rankin,SSSZ} gives $\delta_T(B_1^n)\le(0.74284+o(1))^n$ and hence the stated numerical bound.
\end{proof}

\subsection{Coordinate splitting}

An \textit{$m$-block} is an $m$-odd-distance set all of whose points have the same coordinate sum. Let $b_m(r)$ be the largest size of an $m$-block in $\Z^r$. The following proposition generalizes the coordinate-splitting construction in~\cite{EDHIMPY}.

\begin{Proposition}\label{prop:splitting}
    For all $m\ge0$ and $n,r\ge1$, we have $f_m(n+r-1)\ge b_m(r)f_m(n)$.
\end{Proposition}

\begin{proof}
    Let $A=\{(x_i,\y_i):1\le i\le N\}\subset\Z\times\Z^{n-1}$ be an $m$-odd-distance set, with $x_1\le\cdots\le x_N$. Adding sufficiently separated increasing multiples of $2^{m+1}$ to these first coordinates preserves all distance residues. We can therefore assume that $x_1<\cdots<x_N$ and that all consecutive gaps are arbitrarily large.

    Let $B\subset\Z^r$ be an $m$-block with common coordinate sum $s$. Write $x_i-s=rq_i+\rho_i$, where $0\le\rho_i<r$, and put $\mathbf t_i=(q_i,\ldots,q_i,q_i+\rho_i)$. If the gaps are sufficiently large, then for every $i<j$, each point of $\mathbf t_i+B$ is smaller in every coordinate than each point of $\mathbf t_j+B$.

    Replace each point $(x_i,\y_i)$ by the $|B|$ points $(\mathbf t_i+\mathbf u,\y_i)$, $\mathbf u\in B$. Within one replacement, the distances are those of $B$. Between two replacements, the coordinatewise order gives
    \[
        \|(\mathbf t_j+\mathbf v)-(\mathbf t_i+\mathbf u)\|_1=x_j-x_i
        \qquad(i<j,\ \mathbf u,\mathbf v\in B).
    \]
    Thus every new distance has the required residue modulo $2^{m+1}$. The resulting $N|B|$ points lie in dimension $n+r-1$, which proves the proposition.
\end{proof}

We refer to the operation described in the above proof as \textit{coordinate splitting} with the block \(B\).

\subsection{The block construction}

We start with an observation that reduces the construction to congruences between integer vectors.

\begin{Lemma}\label{lem:conversion}
    Suppose that $m\ge1$ and that vectors $\boldsymbol\sigma_1,\ldots,\boldsymbol\sigma_N\in\{\pm1\}^r$ and $\mathbf a_1,\ldots,\mathbf a_N\in\Z^r$ satisfy $\sum_{k=1}^r a_{i,k}=0$ and
    \begin{equation}\label{eq:triangular}
        \boldsymbol\sigma_i\cdot\mathbf a_i\equiv2^m,
        \qquad
        \boldsymbol\sigma_j\cdot\mathbf a_i\equiv0\quad(j>i)
        \pmod{2^{m+1}}.
    \end{equation}
    Then there is an $m$-block of size $2^N$ in $\Z^r$.
\end{Lemma}

\begin{proof}
    Choose integer vectors $\mathbf g_i\equiv\mathbf a_i\pmod{2^{m+1}}$ successively, with coordinate sum zero, sign vector $\boldsymbol\sigma_i$, and
    \begin{equation}\label{eq:dominance}
        |g_{i,k}|>\sum_{j<i}|g_{j,k}|\qquad(k\in[r]).
    \end{equation}
    To do so, first choose representatives with the prescribed signs and sufficiently large absolute values. Their sum is a multiple of $2^{m+1}$. If it is positive, subtract it from a negative coordinate; if negative, add its absolute value to a positive coordinate. Both signs occur in $\boldsymbol\sigma_i$, as otherwise $\boldsymbol\sigma_i\cdot\mathbf a_i=0$, contrary to \eqref{eq:triangular}. This correction therefore preserves all signs, congruences, and inequalities in \eqref{eq:dominance}.

    Consider all subset sums of $\mathbf g_1,\ldots,\mathbf g_N$. Their coordinate sums are zero, and \eqref{eq:dominance} implies that they are distinct. Given a nonzero difference of two such sums, let $i$ be its largest nonzero index. After reversing the difference if necessary, its coefficient at $\mathbf g_i$ is $1$ and its sign vector is $\boldsymbol\sigma_i$. By \eqref{eq:triangular}, its norm is congruent to $\boldsymbol\sigma_i\cdot\mathbf g_i\equiv2^m\pmod{2^{m+1}}$. Thus these $2^N$ points form an $m$-block.
\end{proof}

\begin{Theorem}\label{thm:blocks}
    For all $m,s\ge1$, we have
    \begin{equation}\label{eq:block-bound}
        b_m(2^s)\ge2^{\sum_{j=1}^s\binom sj\min\{j,m\}}.
    \end{equation}
    In particular, if $r=2^s$ and $m\ge s$, then $b_m(r)\ge r^{r/2}$. For fixed $m$, the lower bound in \eqref{eq:block-bound} is $2^{m(2^s-1)-O_m(s^{m-1})}$. From the other direction, we have $b_m(r) \le 2^{m(r-1)}$.
\end{Theorem}

\begin{proof}
    Label the $2^s$ coordinates by the subsets $X\subseteq[s]$. For every nonempty $S\subseteq[s]$ and $1\le\ell\le\min\{|S|,m\}$, let $S_\ell$ consist of the $\ell$ largest elements of $S$. Define vectors $\mathbf b_{S,\ell}$ and $\mathbf a_{S,\ell}$ by their $X$-coordinates:
    \[
        b_{S,\ell}(X)=\mathbf1_{S\sm S_\ell\subseteq X}\,
                         \mathbf1_{|S_\ell\cap X|\text{ odd}},
        \qquad
        a_{S,\ell}(X)=
        \begin{cases}
            2^{m-\ell}(-1)^{|S|-|X|},&X\subseteq S,\\
            0,&X\not\subseteq S.
        \end{cases}
    \]
    Put $\boldsymbol\sigma_{S,\ell}=\mathbf1-2\mathbf b_{S,\ell}$. Observe that $\mathbf a_{S,\ell}$ has coordinate sum zero. Order the pairs $(S,\ell)$ by decreasing $|S|$, keep those with the same $S$ together, and within each such group use increasing $\ell$. We claim that these vectors satisfy \eqref{eq:triangular} in this order.

    First, if $S\not\subseteq U$, then
    \begin{equation}\label{eq:cancellation}
        \sum_{X\subseteq S}(-1)^{|S|-|X|}b_{U,k}(X)=0.
    \end{equation}
    Indeed, toggling any element of $S\sm U$ leaves $b_{U,k}(X)$ unchanged and reverses the sign of the summand. For the diagonal pairing, only the sets $X=(S\sm S_\ell)\cup Y$, $Y\subseteq S_\ell$, contribute to the corresponding sum, and
    \begin{equation}\label{eq:parity-sum}
        \sum_{X\subseteq S}(-1)^{|S|-|X|}b_{S,\ell}(X)
        =\sum_{\substack{Y\subseteq S_\ell\\|Y|\text{ odd}}}(-1)^{\ell-|Y|}
        =(-2)^{\ell-1}.
    \end{equation}
    The last equality holds because there are $2^{\ell-1}$ odd subsets of $S_\ell$, and all their summands have sign $(-1)^{\ell-1}$. Consequently, $\boldsymbol\sigma_{S,\ell}\cdot\mathbf a_{S,\ell}=(-1)^\ell2^m\equiv2^m\pmod{2^{m+1}}$.

    Now consider a later pair $(U,k)$. If $U\ne S$, then $S\not\subseteq U$, so \eqref{eq:cancellation} gives $\boldsymbol\sigma_{U,k}\cdot\mathbf a_{S,\ell}=0$. If $U=S$, then $k>\ell$, and \eqref{eq:parity-sum} gives
    \[
        \boldsymbol\sigma_{S,k}\cdot\mathbf a_{S,\ell}
        =(-1)^k2^{m-\ell+k}\equiv0\pmod{2^{m+1}}.
    \]
    This proves the claim. There are $\sum_{j=1}^s\binom sj\min\{j,m\}$ pairs, so \Cref{lem:conversion} proves \eqref{eq:block-bound}.

    For $m\ge s$, the identity $\sum_{j=1}^s j\binom sj=s2^{s-1}$ gives the stated block size. In general,
    \[
        \sum_{j=1}^s\binom sj\min\{j,m\}
        =m(2^s-1)-\sum_{j=1}^{m-1}(m-j)\binom sj,
    \]
    where $\binom sj=0$ for $j>s$, proving the fixed-$m$ estimate.

    Finally, reduction modulo $2^m$ is injective on every $m$-block. Indeed, otherwise a nonzero difference would be $2^m\z$ with $\sum_i z_i=0$. Then $\|\z\|_1$ is even, contrary to the required distance residue. Since there are only $2^{m(r-1)}$ residues with a prescribed coordinate sum, the upper bound follows.
\end{proof}

\begin{Example}\label{ex:four-block}
    A $2$-block of size $16$ in $\Z^4$ consists of all subset sums of
    \[
    \begin{aligned}
        \mathbf g_1&=(2,2,2,-6),&\mathbf g_2&=(9,-9,-9,9),\\
        \mathbf g_3&=(17,17,-17,-17),&\mathbf g_4&=(33,-33,33,-33).
    \end{aligned}
    \]
    Each vector has coordinate sum zero, and \eqref{eq:dominance} holds. Writing $\boldsymbol\sigma_i$ for the sign vector of $\mathbf g_i$, we have $\boldsymbol\sigma_i\cdot\mathbf g_i\equiv4\pmod8$ and $\boldsymbol\sigma_i\cdot\mathbf g_j\equiv0\pmod8$ for $j<i$. The proof of \Cref{lem:conversion} therefore applies.
\end{Example}

\subsection{Proofs of the asymptotic lower bounds}

\begin{proof}[Proof of \Cref{thm:dyadic}]
    All points of an $(m+1)$-odd-distance set have coordinate sums of the same parity, so at most $2^{n-1}$ coordinate parity classes occur. In each class, subtract the common parity vector and divide by $2$. This gives an $m$-odd-distance set, and hence
    \begin{equation}\label{eq:parity}
        f_{m+1}(n)\le2^{n-1}f_m(n),
        \qquad f_m(n)\le2^{m(n-1)+1},
    \end{equation}
    where the second inequality follows by iteration from $f_0(n)=2$.

    For the lower bound, fix $\varepsilon>0$. By \Cref{thm:blocks}, for some $r=2^s$ there is an $m$-block of size at least $2^{(m-\varepsilon)(r-1)}$. Starting with the two points $0,2^m\in\Z$, iterate \Cref{prop:splitting} and append zero coordinates when necessary. We obtain $f_m(n)\ge2^{(m-\varepsilon)n-O_{m,\varepsilon}(1)}$. Since $\varepsilon$ is arbitrary, this completes the proof.
\end{proof}

For instance, at $m=2$, the exponent in \eqref{eq:block-bound} is $2(2^s-1)-s$. Thus \Cref{prop:splitting,thm:blocks} and \eqref{eq:parity} give $4^r/(2r)\le f_2(r)\le4^r/2$ for every power of two $r\ge2$.

\begin{proof}[Proof of the lower bounds in \Cref{thm:cliques}]
    If $r=2^s\ge2$, take $m\ge s$. By \Cref{thm:blocks}, there is an $m$-block of size $r^{r/2}$ in dimension $r$. Splitting the coordinate of the two-point set gives $\omega(\Godd{\R_1^r})\ge2r^{r/2}$. For $r=1$, the same inequality is immediate.

    For arbitrary $n$, write $n=\sum_i r_i$ as a sum of distinct powers of two. Take the preceding blocks, all with the same sufficiently large parameter $m$; if $r_i=1$, use a singleton. Successive coordinate splitting gives a set of size $2\prod_i r_i^{r_i/2}$ in dimension $1+\sum_i(r_i-1)\le n$.

    It remains to estimate this product. Put $p_i=r_i/n$, in decreasing order, with indices starting at zero. Since $p_{i+1}\le p_i/2$, the tails satisfy $\sum_{i\ge j}p_i\le2^{-j}$ and hence $\sum_i ip_i\le1$. The log-sum inequality applied to $p_i$ and $2^{-i-1}$ gives
    \[
        -\sum_i p_i\log p_i\le\sum_i p_i(i+1)\log2\le2\log2.
    \]
    Therefore $\sum_i r_i\log r_i\ge n\log n-2n\log2$, which proves $\omega(\Godd{\R_1^n})\ge2^{1-n}n^{n/2}$.
\end{proof}

\begin{Remark}\label{rem:ceiling}
    The block size $r^{r/2}$ is optimal within this subset-sum construction. Indeed, suppose that $N$ zero-sum generators satisfy \eqref{eq:dominance} and their subset sums form an $m$-block. Comparing the norms of $\mathbf g_i$ and $\mathbf g_i+\mathbf g_j$, $j<i$, gives \eqref{eq:triangular}. Hence no sign vector is an integer linear combination of its successors and $\mathbf1$.

    Reverse their order, start with $\mathbf1$, and mark those vectors that increase the real span, including $\mathbf1$. If there are $k$ marked vectors, the other $N+1-k$ additions each enlarge the set of integer combinations by an integer factor of at least two. Project onto $k$ coordinates on which the marked vectors are independent, and let $D$ be the determinant of their sign matrix. Their integer span has index $|D|$ in $\Z^k$, whereas all integer combinations of sign vectors lie in the subgroup of vectors with equal coordinate parities, of index $2^{k-1}$. The total enlargement factor is therefore at most $|D|/2^{k-1}$. Adding an independent vector preserves this factor, while each dependent addition multiplies it by its index. Hadamard's determinant inequality now gives
    \[
        2^{N+1-k}\le\frac{|D|}{2^{k-1}}\le\frac{k^{k/2}}{2^{k-1}},
    \]
    and thus $2^N\le r^{r/2}$.

    Coordinate splitting does not improve this bound: if $\sum_i(r_i-1)\le n-1$, then monotonicity of $r\log r/(r-1)$ gives $2\prod_i r_i^{r_i/2}\le2n^{n/2}$. We emphasize that this argument does not bound arbitrary odd-distance sets or arbitrary blocks.
\end{Remark}

\section{The chromatic number}\label{sec:chromatic}

\subsection{Finite congruence graphs}

Identify points of $\R^n$ that differ by a vector in $2\Z^n$, and represent each resulting class by its point in $[0,2)^n$. On this torus $(\R/2\Z)^n$, let $F_n$ be the graph joining $\x,\y$ whenever $\boldsymbol\sigma\cdot(\x-\y)\equiv1\pmod2$ for some $\boldsymbol\sigma\in\{\pm1\}^n$. Every odd-distance pair gives such a congruence. The following lemma allows us to use finite subgraphs of $F_n$ to get a lower bound on $\chi(\Godd{\R_1^n})$.

\begin{Lemma}\label{lem:transfer}
    For every finite $A\subset(\R/2\Z)^n$, we have $\chi(F_n[A])\le\chi(\Godd{\R_1^n})$.
\end{Lemma}

\begin{proof}
    First, recall that every finite coloring of $\Z^n$ contains a monochromatic box $\prod_i\{u_i,v_i\}$ with $u_i<v_i$. For completeness, we prove the finite version by induction on $n$. In dimension one, this is the pigeonhole principle. Suppose that $[L]^{n-1}$ suffices for $k$ colors. Among $k^{L^{n-1}}+1$ parallel layers, two have the same color pattern; apply the induction hypothesis to this pattern and take the product with the two layer indices.

    Now let $c:\R^n\to[k]$ be a proper coloring of $\Godd{\R_1^n}$, and choose the representatives of $A$ in $[0,2)^n$. Color $\z\in\Z^n$ by the tuple $(c(\x+2\z))_{\x\in A}$. Take a monochromatic box $Q=\prod_i\{u_i,v_i\}$ in this auxiliary coloring. For each fixed $\x\in A$, all points $\x+2\z$, $\z\in Q$, have one color, which we assign to $\x$.

    We claim that this is a proper coloring of $F_n[A]$. Indeed, let $\x,\y$ be adjacent, and choose $\boldsymbol\sigma$ with $\boldsymbol\sigma\cdot(\x-\y)\equiv1\pmod2$. Take opposite corners $\z,\z'\in Q$ such that $z_i-z_i'=\sigma_i(v_i-u_i)$. Since $|x_i-y_i|<2$, the difference $(\x+2\z)-(\y+2\z')$ has sign vector $\boldsymbol\sigma$. Its norm is
    \[
        \boldsymbol\sigma\cdot(\x-\y)+2\sum_i(v_i-u_i),
    \]
    a positive odd integer. Thus these two points receive different colors under $c$, and so do $\x$ and $\y$ in the induced coloring of $A$. This proves the claim and the lemma.
\end{proof}

We emphasize that the corners in this proof may depend on the pair $\x,\y$. The argument does not assert that a clique in $F_n$ can be lifted to an odd-distance set in $\R^n$.

For a power of two $q\ge2$, define an auxiliary graph $F_{n,q}$ on $(\Z/q\Z)^n$. Write its vertices as $(a,h_1,\ldots,h_{n-1})$, and join two of them if
\begin{equation}\label{eq:finite-adjacency}
    (a-a')+\sum_{i=1}^{n-1}\varepsilon_i(h_i-h_i')\equiv q/2\pmod q
    \quad\text{for some }\varepsilon\in\{0,1\}^{n-1}.
\end{equation}
Choose integer representatives in $\{0,\ldots,q-1\}$. The map
\begin{equation}\label{eq:finite-map}
    (a,h_1,\ldots,h_{n-1})\longmapsto
    \frac1q\left(-h_1,\ldots,-h_{n-1},2a+\sum_i h_i\right)
    \pmod{2\Z^n}
\end{equation}
is injective and maps edges to edges of $F_n$. To see the latter, take the scalar product with $(1-2\varepsilon_1,\ldots,1-2\varepsilon_{n-1},1)$; its value is $2(a+\sum_i\varepsilon_i h_i)/q$. Hence \Cref{lem:transfer} gives
\begin{equation}\label{eq:transfer-finite}
    \chi(\Godd{\R_1^n})\ge\chi(F_{n,q})\ge\frac{q^n}{\alpha(F_{n,q})}.
\end{equation}

\subsection{Antipodal-free sets and additive cubes}

For a power of two $q$, call a set $A\subset\Z/q\Z$ \textit{antipodal-free} if $A\cap(A+q/2)=\varnothing$. We will use the following standard form of Kneser's addition theorem: if nonempty subsets $U,V$ of a finite cyclic group have a sumset $U+V=\{u+v:u\in U,\ v\in V\}$ that is not invariant under any nonzero translation, then $|U+V|\ge|U|+|V|-1$. See Tao and Vu~\cite{TaoVu}, or the short proof by DeVos~\cite{DeVos}. This is the only sumset theorem needed below.

\begin{Lemma}\label{lem:overlap}
    Let $q$ be a power of two, let $A\subset\Z/q\Z$ be antipodal-free, and put $a=|A|$ and $r(h)=|A\cap(A+h)|$. For every integer $p\ge2$, we have
    \begin{equation}\label{eq:moment}
        \sum_h r(h)^p\le\frac{2}{p+1}a^{p+1}+\frac{p-1}{p+1}a^p.
    \end{equation}
\end{Lemma}

\begin{proof}
    We can assume that $a>0$. Put $d(h)=a-r(h)=|A\mathbin\triangle(A+h)|/2$. The triangle inequality for symmetric difference gives $d(h+h')\le d(h)+d(h')$. Moreover, $d(0)=0$ and $d(q/2)=a$.

    For $0\le u<a$, let $S_u=\{h:d(h)\le u\}$ and $\phi(u)=|S_u|-1$. If $u+v<a$, then $S_u+S_v\subseteq S_{u+v}$ contains $0$ but not $q/2$. Such a set cannot be invariant under a nonzero translation $t$: since $q$ is a power of two, some multiple of $t$ is $q/2$. Kneser's theorem therefore gives
    \begin{equation}\label{eq:superadditive}
        \phi(u+v)\ge\phi(u)+\phi(v)\qquad(u,v\ge0,\ u+v<a).
    \end{equation}

    For $p\ge1$, put $I_p=\int_0^a(a-u)^{p-1}\phi(u)\,du$. Since $\sum_h r(h)=a^2$, we have $I_1=a^2-a$. Integrating \eqref{eq:superadditive} over $u,v\ge0$, $u+v<a$, with weight $(a-u-v)^{p-2}$ gives
    \[
        \frac{2}{p-1}I_p\le aI_{p-1}-I_p,
        \qquad
        I_p\le\frac{2a^{p-1}}{p(p+1)}(a^2-a),
    \]
    where the second inequality follows by iteration. Now sum the identity $r(h)^p=p\int_{d(h)}^a(a-u)^{p-1}\,du$ over $h$. This gives $\sum_h r(h)^p=a^p+pI_p$, and \eqref{eq:moment} follows.
\end{proof}

For a subset $A$ of a finite abelian group $G$ and $k\ge1$, let $Q_k(A)$ count the tuples $(x,h_1,\ldots,h_k)\in G^{k+1}$ such that all points $x+\sum_i\varepsilon_i h_i$, $\varepsilon\in\{0,1\}^k$, belong to $A$. We call these configurations \textit{additive cubes}; repeated vertices are allowed. Note that $Q_1(A)=|A|^2$ and
\begin{equation}\label{eq:cube-recursion}
    Q_k(A)=\sum_{h\in G}Q_{k-1}(A\cap(A+h)).
\end{equation}

\begin{Lemma}\label{lem:cubes}
    For every fixed $k\ge1$, uniformly over powers of two $q$ and antipodal-free sets $A\subset\Z/q\Z$, we have
    \begin{equation}\label{eq:cube-bound}
        Q_k(A)\le\frac{2^k}{(k+1)!}|A|^{k+1}+O_k(|A|^k).
    \end{equation}
    Moreover, for subsets $A_\varepsilon$ of any finite abelian group,
    \begin{equation}\label{eq:cube-CS}
        \sum_{x,h_1,\ldots,h_k}
        \prod_{\varepsilon\in\{0,1\}^k}
        \mathbf1_{A_\varepsilon}\left(x+\sum_i\varepsilon_i h_i\right)
        \le\prod_{\varepsilon\in\{0,1\}^k}Q_k(A_\varepsilon)^{1/2^k}.
    \end{equation}
\end{Lemma}

\begin{proof}
    We prove the first assertion by induction on $k$, starting with $Q_1(A)=|A|^2$. Every intersection $A\cap(A+h)$ is antipodal-free. Thus \eqref{eq:cube-recursion} and \Cref{lem:overlap} multiply the leading coefficient at the $k$th step by $2/(k+1)$, giving $2^k/(k+1)!$. The error is $O_k(|A|^k)$ because, for $k\ge2$,
    \[
        \sum_h r(h)^{k-1}\le |A|^{k-2}\sum_h r(h)=|A|^k.
    \]

    The second assertion follows by repeated Cauchy--Schwarz. We include the details to avoid introducing any additional machinery. Use normalized averages, and write $x=\sum_i x_i^0$ and $h_i=x_i^1-x_i^0$. Every tuple $(x,h_1,\ldots,h_k)$ has exactly $|G|^{k-1}$ preimages, so this substitution preserves the normalized average. The factor at $\varepsilon$ becomes $\mathbf1_{A_\varepsilon}(\sum_i x_i^{\varepsilon_i})$.

    Fix a coordinate $i$ and first average over $x_i^0,x_i^1$. The result is a product $U_0U_1$ of two nonnegative functions of the remaining variables, corresponding to the faces $\varepsilon_i=0,1$. Cauchy--Schwarz bounds its average by $(\mathbb E U_0^2\,\mathbb E U_1^2)^{1/2}$. In each square, the functions on one face have been copied to the opposite face. Repeat this argument in coordinates $1,\ldots,k$. We obtain $2^k$ expressions, each with a single vertex function copied to every vertex and each raised to the power $1/2^k$. These expressions are $Q_k(A_\varepsilon)/|G|^{k+1}$. Multiplying by $|G|^{k+1}$ proves \eqref{eq:cube-CS}. See also the cube Cauchy--Schwarz argument in~\cite{TaoVu}.
\end{proof}

\subsection{The chromatic lower bound and its sharpness}

\begin{Proposition}\label{prop:alpha}
    For fixed $n\ge2$, as $q$ tends to infinity through powers of two, we have
    \[
        \alpha(F_{n,q})\le\frac{q^n}{2n!}+O_n(q^{n-1}).
    \]
\end{Proposition}

\begin{proof}
    Let $C$ be an independent set in $F_{n,q}$. For every $\varepsilon\in\{0,1\}^{n-1}$, the projected set
    \[
        A_\varepsilon=\left\{a+\sum_{i=1}^{n-1}\varepsilon_i h_i:
                       (a,h_1,\ldots,h_{n-1})\in C\right\}
    \]
    is antipodal-free by \eqref{eq:finite-adjacency}, and therefore has size at most $q/2$. Every vertex of $C$ contributes to the sum in \eqref{eq:cube-CS}, with $k=n-1$. Applying both assertions of \Cref{lem:cubes}, we obtain
    \[
        |C|\le\frac{2^{n-1}}{n!}\left(\frac q2\right)^n+O_n(q^{n-1})
             =\frac{q^n}{2n!}+O_n(q^{n-1}),
    \]
    as desired.
\end{proof}

\begin{proof}[Proof of \Cref{thm:chromatic}]
    For $n\ge2$, combine \Cref{prop:alpha} with \eqref{eq:transfer-finite} and let $q$ tend to infinity through powers of two. This gives $\chi(\Godd{\R_1^n})\ge2n!$. For $n=1$, the assertion is immediate. The upper bound is \eqref{eq:known-upper}, and Stirling's formula gives the logarithmic asymptotic.
\end{proof}

For the sake of completeness, we show that the coefficient in \Cref{prop:alpha} is sharp. Normalize measure on $(\R/2\Z)^n$ so that $[0,2)^n$ has measure one.

\begin{Proposition}\label{prop:density}
    For every fixed $n\ge1$, we have
    \[
        \lim_{\substack{q\to\infty\\q\text{ a power of }2}}
        \frac{\alpha(F_{n,q})}{q^n}=\frac1{2n!}.
    \]
    Moreover, the largest measure of a measurable independent set in $F_n$ is $1/(2n!)$.
\end{Proposition}

\begin{proof}
    Recall the periodic set $S=\Lambda+\tfrac12 B_1^n$ from the proof of \Cref{thm:cliques}. Its image in $(\R/2\Z)^n$ has measure $1/(2n!)$ and is independent even in $F_n$. Indeed, for $\lambda\in\Lambda$ and $\mathbf u,\mathbf v\in\tfrac12 B_1^n$, every signed sum of $\lambda+\mathbf u-\mathbf v$ is an even integer plus a number of absolute value less than one, and hence is not an odd integer.

    Average a uniformly translated copy of $S$ over the vertices embedded by \eqref{eq:finite-map}. Some translate contains at least $q^n/(2n!)$ of them. This proves the reverse asymptotic inequality for $n\ge2$; for $n=1$, the graph is a perfect matching, so equality holds for every $q$.

    Conversely, let $B$ be a measurable independent set in $F_n$. Averaging its intersections with translates of these same $q^n$ vertices gives $q^n\mu(B)\le\alpha(F_{n,q})$. Letting $q\to\infty$ proves $\mu(B)\le1/(2n!)$, as desired.
\end{proof}

\begin{Remark}
    Averaging translates of $S$ gives $\alpha(H)\ge|V(H)|/(2n!)$ for every finite subgraph $H$ of $F_n$. The same argument applies to nonnegative vertex weights. Thus the lower bound $2n!$ cannot be improved through the independence ratio alone. Likewise, the measurable periodic independent set used for the covering upper bound already has the largest possible density. Reducing the remaining $O(n\log n)$ gap requires more economical coverings or partitions, or a lower bound involving the interaction between color classes. Determining the leading coefficient of $\log\omega(\Godd{\R_1^n})/(n\log n)$ is a separate problem.
\end{Remark}

\appendix
\crefalias{section}{appendix}

\section{Clique numbers in dimensions three and four}\label{app:small-cliques}

In this appendix, we determine both clique numbers by the same elementary trigonometric argument.

\begin{Theorem}\label{thm:small-cliques}
    We have
    \[
        \omega(\Godd{\R_1^3})=8,
        \qquad \omega(\Godd{\R_1^4})=32.
    \]
    More precisely, $f_m(3)=8$ for $m\ge1$, while $f_0(4)=2$, $f_1(4)=16$, and $f_m(4)=32$ for $m\ge2$.
\end{Theorem}

\begin{proof}
    The lower bounds $f_1(3)\ge8$ and $f_1(4)\ge16$ follow from~\cite{EDHIMPY}, or by iterating \Cref{prop:splitting} with the $1$-block $\{(0,0),(1,-1)\}$. Likewise, \Cref{ex:four-block} and coordinate splitting give $f_2(4)\ge32$. Scaling gives the corresponding lower bounds for larger $m$. The equalities for $m=0,1$ also follow from \eqref{eq:parity}.

    For the upper bounds, let $n\in\{3,4\}$ and put
    \[
        \Sigma=\{1\}\times\{\pm1\}^{n-1},
        \qquad
        K(\z)=\prod_{\boldsymbol\sigma\in\Sigma}
        \cos\left(\frac\pi2\boldsymbol\sigma\cdot\z\right).
    \]
    Observe that $K(0)=1$, while $K(\z)=0$ whenever $\|\z\|_1$ is an odd integer. Repeated use of the product-to-sum identity gives
    \[
        K(\z)=2^{-|\Sigma|}
        \sum_{\varepsilon\in\{\pm1\}^{\Sigma}}
        \cos\left(\frac\pi2
        \left(\sum_{\boldsymbol\sigma\in\Sigma}
        \varepsilon_{\boldsymbol\sigma}\boldsymbol\sigma\right)\cdot\z\right).
    \]
    Let $A$ be a finite odd-distance set. Then $\sum_{\x,\y\in A}K(\x-\y)=|A|$. Every term on the right contributes a nonnegative amount to this sum, since for any real linear form $\ell$,
    \[
        \sum_{\x,\y\in A}\cos\bigl(\ell(\x)-\ell(\y)\bigr)
        =\left(\sum_{\x\in A}\cos\ell(\x)\right)^2
         +\left(\sum_{\x\in A}\sin\ell(\x)\right)^2.
    \]
    Each sign assignment with $\sum_{\boldsymbol\sigma}\varepsilon_{\boldsymbol\sigma}\boldsymbol\sigma=0$ contributes $2^{-|\Sigma|}|A|^2$. It remains to count these assignments.

    For $n=3$, the positive signs select two vertices of $\{\pm1\}^2$ with sum zero. There are two such antipodal pairs, so $|A|\ge(2/16)|A|^2$ and $|A|\le8$.

    For $n=4$, the positive signs select four vertices of $\{\pm1\}^3$ with sum zero. If they contain an antipodal pair, they are a union of two such pairs, giving $\binom42=6$ choices. Otherwise they select one vertex from each antipodal pair, say $\eta_{a,b}(1,a,b)$ for $a,b\in\{\pm1\}$. Regard the four signs $\eta_{a,b}$ as a $2\times2$ array. The zero-sum condition says that each row and each column has sum zero, so the array is one of the two alternating sign arrays. There are therefore eight assignments in total, and $|A|\ge(8/256)|A|^2$ gives $|A|\le32$.
\end{proof}

\section{The chromatic number in dimension three}\label{app:chromatic3}

For a power of two $q\ge2$, let $L_q$ be the graph on $(\Z/q\Z)^3$ in which two vertices are adjacent if one coordinate of their difference, or the sum of its coordinates, is $q/2$ modulo $q$. This is a more symmetric description of $F_{3,q}$. Indeed, the map $(a,h_1,h_2)\mapsto(-a,a+h_1,a+h_2)$ is an isomorphism: the three coordinate forms and their sum are $-a,a+h_1,a+h_2,a+h_1+h_2$, and $-q/2\equiv q/2\pmod q$. Thus \eqref{eq:transfer-finite} gives
\begin{equation}\label{eq:L-transfer}
    \chi(\Godd{\R_1^3})\ge\chi(L_q).
\end{equation}

\begin{Theorem}\label{thm:chromatic3}
    We have $14\le\chi(\Godd{\R_1^3})\le16$. The lower bound is computer-assisted.
\end{Theorem}

\begin{proof}
    For the upper bound, color $\x\in\R^3$ by the four parities
    \[
        \bigl(\lfloor x_1+x_2+x_3\rfloor,
              \lfloor x_1+x_2-x_3\rfloor,
              \lfloor x_1-x_2+x_3\rfloor,
              \lfloor-x_1+x_2+x_3\rfloor\bigr)\pmod2.
    \]
    For each odd-distance pair, one of these forms differs by a signed odd integer, so its floors have different parities. This gives $16$ colors.

    For the lower bound, the program in \Cref{app:code} verifies that $\chi(L_4)=14$, and \eqref{eq:L-transfer} applies. We describe the exhaustive search to justify this computer-assisted step. The graph $L_4$ has $64$ vertices and is $43$-regular. Encode $(a,b,c)$ by $16a+4b+c$. The program first verifies a cover by fourteen independent sets, all listed explicitly in its source.

    To exclude thirteen colors, first fix the colors of the clique $\{0,2\}^3$ to $0,\ldots,7$. At each subsequent step, choose an uncolored vertex and branch on every permitted color already used, and on one new color if fewer than thirteen have been used. All unused colors are interchangeable, so this enumerates every possible coloring up to color names. A branch is rejected only when a vertex sees all thirteen colors, and succeeds only when every vertex has been colored. The choice of vertex and the order of the branches affect only the running time. Every assignment is reversed when returning from its branch.

    The program uses only integer arithmetic. Its output, reproduced in \Cref{app:code}, confirms that every branch fails. This completes the proof.
\end{proof}

The independence numbers of these graphs admit an exact formula. In particular, they illustrate the limitation of the independence-ratio method in a fixed dimension.

\begin{Proposition}\label{prop:alpha3}
    For every power of two $q\ge2$, we have $\alpha(L_q)=(q^3+2q)/12$.
\end{Proposition}

\begin{proof}
    We first sharpen \Cref{lem:overlap} at $p=2$. Retain its notation, and suppose that $a>0$. For integers $0\le i<a$, we have $\phi(i)=|S_i|-1$ and $\sum_{i=0}^{a-1}\phi(i)=a^2-a$. Summing \eqref{eq:superadditive} over all nonnegative integers $i,j$ with $i+j<a$ gives
    \[
        3\sum_{i=0}^{a-1}i\phi(i)\ge(2a-1)(a^2-a).
    \]
    Counting integer levels and using this inequality, we obtain
    \begin{equation}\label{eq:energy-sharp}
    \begin{aligned}
        \sum_h r(h)^2
        &=a^2+(2a-1)(a^2-a)-2\sum_{i=0}^{a-1}i\phi(i)\\
        &\le\frac{2a^3+a}{3}.
    \end{aligned}
    \end{equation}
    The same bound is immediate for the empty set.

    Now let $C$ be independent in $L_q$. Its four projections onto $x_1,x_2,x_3,x_1+x_2+x_3$ are antipodal-free sets $A_1,A_2,A_3,A_4$, each of size at most $q/2$. Write $E(A)=\sum_h|A\cap(A+h)|^2$. Two applications of Cauchy--Schwarz bound the number of solutions of $x_1+x_2+x_3=x_4$, $x_i\in A_i$, by $\prod_{i=1}^4 E(A_i)^{1/4}$. Namely, apply Cauchy--Schwarz first to the numbers of representations of $x_1+x_2=x_4-x_3$, and then to each of the two resulting mixed energies. By \eqref{eq:energy-sharp}, we have $|C|\le(2(q/2)^3+q/2)/3=(q^3+2q)/12$.

    For equality, take $I=\{0,\ldots,q/2-1\}$ and $C=\{(-x,y,z):x,y,z\in I,\ y+z-x\in I\}$, with arithmetic modulo $q$. All four projections are antipodal-free, and
    \[
        |C|=E(I)=(q/2)^2+2\sum_{j=1}^{q/2-1}j^2=\frac{q^3+2q}{12},
    \]
    as desired.
\end{proof}

\begin{Remark}
    The ratio $q^3/\alpha(L_q)$ tends to $12$, whereas $\chi(L_4)=14$. Thus the independence density determined in \Cref{prop:density} does not determine the number of independent sets needed for a coloring. Whether $\chi(\Godd{\R_1^3})$ is $14$, $15$, or $16$ remains open here.
\end{Remark}

\section{Program code}\label{app:code}

The following is the complete source used in \Cref{thm:chromatic3}. It constructs $L_4$ from its definition, verifies a cover by fourteen independent sets, and exhaustively excludes thirteen colors. The search and its symmetry reduction are justified in \Cref{app:chromatic3}. No external libraries or floating-point computations are used. With GCC, save the listing as \texttt{verify\_chromatic\_3d.cpp} and run
\begin{verbatim}
g++ -O3 -std=c++17 verify_chromatic_3d.cpp -o verify_chromatic_3d
./verify_chromatic_3d
\end{verbatim}
The output is
\begin{verbatim}
14-color cover verified
13-colorable: no
Search nodes: 6865814
Verified: chi(L_4) = 14
\end{verbatim}
The integer bit operations count set bits and locate the first set bit; the latter operation is used only on nonzero masks. Every assignment updates the neighbor-color counts, and undoing it reverses exactly those updates. The program returns a nonzero exit code if the cover is invalid or if a thirteen-coloring is found.

\begin{lstlisting}
// Exact certificate for chi(L_4)=14, where L_4 is the graph defined
// in Appendix B of this paper.
// Compile: g++ -O3 -std=c++17 verify_chromatic_3d.cpp -o verify_chromatic_3d
// Run:     ./verify_chromatic_3d
// No external libraries or floating-point operations are used.
#include <algorithm>
#include <array>
#include <cstdint>
#include <iostream>
#include <vector>

namespace {
constexpr int N = 64;
constexpr int LIMIT = 13;
std::array<std::uint64_t, N> adj{};
std::array<int, N> color{};
std::array<std::array<unsigned char, LIMIT>, N> counts{};
std::array<unsigned, N> forbidden{};
std::array<int, LIMIT> size{};
std::uint64_t uncolored = ~std::uint64_t(0);
std::uint64_t nodes = 0;

bool edge(int u, int v) {
    if (u == v) return false;
    int a = ((u/16) - (v/16) + 4) % 4;
    int b = (((u/4)%4) - ((v/4)%4) + 4) % 4;
    int c = ((u%4) - (v%4) + 4) % 4;
    return a == 2 || b == 2 || c == 2 || (a+b+c)%4 == 2;
}
void assign(int v, int c) {
    color[v] = c;
    uncolored &= ~(std::uint64_t(1) << v);
    ++size[c];
    std::uint64_t bits = adj[v];
    while (bits) {
        int w = __builtin_ctzll(bits); bits &= bits-1;
        if (++counts[w][c] == 1) forbidden[w] |= 1U << c;
    }
}
void undo(int v, int c) {
    std::uint64_t bits = adj[v];
    while (bits) {
        int w = __builtin_ctzll(bits); bits &= bits-1;
        if (--counts[w][c] == 0) forbidden[w] &= ~(1U << c);
    }
    --size[c];
    uncolored |= std::uint64_t(1) << v;
    color[v] = -1;
}
bool search(int used) {
    ++nodes;
    if (!uncolored) return true;
    int v = -1, sat = -1, deg = -1;
    for (std::uint64_t bits = uncolored; bits; bits &= bits-1) {
        int w = __builtin_ctzll(bits);
        int s = __builtin_popcount(forbidden[w]);
        if (s == LIMIT) return false;
        int d = __builtin_popcountll(adj[w] & uncolored);
        if (s > sat || (s == sat && d > deg)) {
            v = w; sat = s; deg = d;
        }
    }
    // Sorting the available old colors affects only the search order.
    std::array<int, LIMIT> options{};
    int num = 0;
    for (int c = 0; c < used; ++c)
        if (!(forbidden[v] & (1U << c))) options[num++] = c;
    std::sort(options.begin(), options.begin()+num,
              [](int a, int b) {
                  return size[a] != size[b] ? size[a] > size[b] : a < b;
              });
    for (int i = 0; i < num; ++i) {
        int c = options[i]; assign(v,c);
        if (search(used)) return true;
        undo(v,c);
    }
    // All unused colors are interchangeable, so try just one of them.
    if (used < LIMIT) {
        assign(v,used);
        if (search(used+1)) return true;
        undo(v,used);
    }
    return false;
}
}

int main() {
    color.fill(-1);
    for (int u = 0; u < N; ++u) {
        for (int v = 0; v < N; ++v)
            if (edge(u,v)) adj[u] |= std::uint64_t(1) << v;
        if (__builtin_popcountll(adj[u]) != 43) {
            std::cerr << "Incorrect graph degree\n"; return 2;
        }
    }
    const std::vector<std::vector<int>> cover = {
        {1,4,5,16,17,20}, {41,44,45,56,57,60}, {9,12,13,24,25,28},
        {3,6,7,18,19,22}, {35,38,39,50,51,54}, {10,11,14,59,62,63},
        {8,12,15,24,27,31}, {17,20,21,32,33,36}, {34,37,38,49,50,53},
        {43,46,47,58,59,62}, {26,29,30,41,42,45}, {0,3,7,48,52,55},
        {2,61}, {23,40}
    };
    std::uint64_t seen = 0;
    for (const auto& cell: cover) {
        for (int u: cell) {
            if (u < 0 || u >= N) return 2;
            seen |= std::uint64_t(1) << u;
            for (int v: cell)
                if (edge(u,v)) {
                    std::cerr << "Invalid independent set\n";
                    return 2;
                }
        }
    }
    if (seen != ~std::uint64_t(0)) {
        std::cerr << "Incomplete cover\n"; return 2;
    }
    std::cout << "14-color cover verified\n" << std::flush;
    const std::array<int,8> clique = {0,2,8,10,32,34,40,42};
    for (int i=0; i<8; ++i) {
        for (int j=0; j<i; ++j)
            if (!edge(clique[i],clique[j])) return 2;
        assign(clique[i],i);
    }
    bool feasible = search(8);
    std::cout << "13-colorable: " << (feasible ? "yes" : "no") << '\n';
    std::cout << "Search nodes: " << nodes << '\n';
    if (feasible) {
        for (int v=0; v<N; ++v)
            std::cout << v << ':' << color[v] << ' ';
        std::cout << '\n';
        return 1;
    }
    std::cout << "Verified: chi(L_4) = 14\n";
    return 0;
}
\end{lstlisting}

\end{document}